\pdfoutput=1
\DeclareUnicodeCharacter{228B}{\ensuremath{\supsetneq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{221E}{\ensuremath{\infty}}
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  
  \usepackage[utf8]{inputenc}
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi

\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=24mm]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Spines in countable posets of finite width},
  pdfauthor={Shan Chenxi},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{Spines in countable posets of finite width}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{Preprint, version 1}
\author{Shan Chenxi \\ City University of Hong Kong}
\date{}

\begin{document}
\maketitle
\begin{abstract}
A spine of a partially ordered set is a chain that meets every class of
some partition into antichains. We prove that every countable poset of
finite width has a spine. The proof constructs maximal tubes. Its key
step is a finite-state greedy selection on a descending ladder of ray
ideals: at each cut, the number of distinct continuations is at most one
more than the width. Stabilizing entire final segments allows the
finite-cut selections to be combined without losing an earlier
obstruction.
\end{abstract}

\section{Introduction}\label{introduction}

Aharoni and Korman proved that a poset of width two has a spine and
asked whether the same conclusion holds under the finite antichain
condition {[}1{]}. Hollom's counterexample has antichains of arbitrarily
large finite size {[}4{]}. It leaves a particularly clean question: what
does a uniform bound on width buy us when we try to choose a single
spine? Duffus and Goddard singled out countable width three {[}3,
p.~91{]}. The finite-width formulation also appears in {[}2, Conjecture
2.2{]} and {[}6, Conjecture 16{]}.

\textbf{Theorem 1.} Let \(P\) be a countable poset of finite width. Then
there is a chain \(C\) and a partition of \(P\) into antichains, each of
which meets \(C\).

We follow Hollom in seeking a maximal tube first {[}5, Proposition
4.3{]}. The difficulty is that adding points one at a time gives no
control at a limit: a point already in the tube might acquire infinitely
many incomparable neighbors. We instead look for a local certificate
that remains valid as the tube grows. The width bound enters a second
time when we build that certificate. A search may have infinitely many
possible histories, but at a fixed cut it has at most \(w+1\) possible
continuations, where \(w\) is the width bound. This is enough to
stabilize whole tails of the search. Hollom's cut decomposition reduces
the dense part to such local problems; the locally finite
incomparability result of Zaguia {[}7, Theorem 6{]} enters at the final
transfer to a spine.

Fix a partition into at most \(w\) chains when the width is at most
\(w\). Such a partition follows by applying finite Dilworth to
increasing finite induced subposets and diagonalizing the assignments to
\(w\) labels. We call these chains \emph{tracks}. The word ``above''
means strictly above unless stated otherwise.

\section{Local certificates}\label{local-certificates}

Write \(N(x)\) for the set of points incomparable with \(x\), and put
\[F(S)=\{x: |N(x)\cap S|<\infty\}.\] A \emph{tube} is a set
\(T\subseteq F(T)\). It is maximal precisely when \(T=F(T)\): a point of
\(F(T)\setminus T\) can always be added. A \emph{protected tube} is a
tube \(S\) such that every \(x\in S\) has only finitely many
incomparable neighbors in \(F(S)\). The extra condition controls future
additions, not just neighbors already in \(S\).

Suppose every nonempty induced subposet of \(P\) has a nonempty
protected tube. To see that this suffices, take the union \(U\) of a
nested family of protected tubes. For each member \(S\) of the family we
have \(U\subseteq F(S)\), since all later members are tubes. Hence each
\(x\in S\) has finitely many neighbors in \(U\). It also has finitely
many in \(F(U)\), which is contained in \(F(S)\). So \(U\) is protected,
and Zorn's lemma gives a maximal protected tube \(S\).

If \(R=F(S)\setminus S\) is nonempty, choose a nonempty protected tube
\(B\) in the induced subposet \(R\). A point of \(B\) has only finitely
many neighbors in \(S\), and a point of \(S\) has only finitely many in
\(F(S)\). Thus \(S\cup B\) is a tube. Moreover, \[
F(S\cup B)\subseteq F(S),\qquad F(S\cup B)\cap R\subseteq F_R(B),
\] where \(F_R\) is defined inside \(R\). These two inclusions show that
points of both \(S\) and \(B\) are protected in \(S\cup B\),
contradicting the choice of \(S\). It follows that \(S=F(S)\).

An open subposet here means one with no maximal or minimal point. If Q
is convex in P and S is a chain without endpoints that is protected in
Q, then S is protected in P. Indeed for x in S and y in \(F_P(S)\)
incomparable to x, there are infinitely many points of S on either side
of x, hence comparable to y except for finitely many. A comparable one
on the lower side must lie below y and one on the upper side above y.
Thus y lies in Q by convexity.

We use \textbf{ray ideals} in a poset A: sets I = \(\downarrow R\)
generated by an increasing sequence R of order type \(\omega\), using
the inclusive down-closure. Equivalently, in a countable poset these are
nonempty directed downsets without a largest element (enumerate their
elements and recursively take strictly increasing upper bounds). Ray
filters are dual. By choosing an infinite subsequence of a generating
ray on one of the finitely many fixed chain tracks, assign to every I
one such cofinal track. For ray ideals define

\[B \prec I \quad\Longleftrightarrow\quad \exists i\in I\ \forall b\in B,\ b<i.\]

This implies strict inclusion \(B\subsetneq I\), and is transitive. Two
distinct ideals assigned to the same track are always
\(\prec\)-comparable: their intersections with the track are initial
segments generating the ideals; a track element in the difference bounds
the smaller ideal strictly. In particular strict inclusion between these
ideals gives \(\prec\).

\section{The ladder lemma}\label{the-ladder-lemma}

Let A be a countable finite-width poset in which no bounded interval
contains an infinite strictly decreasing sequence. Suppose A contains
increasing \(\omega\)-rays \(C_0\), \(C_1\), \ldots{} with \(C_{n+1}\)
wholly below \(C_n\) and with \(a_n\) = min \(C_n\) coinitial in A. We
prove that A contains a protected chain without endpoints.

Let E be all ray ideals in A, \(E_n\) = \{I in E : \(a_n\) in I\}, and
m(I) the least n with I in \(E_n\). Order E linearly by decreasing m,
using within each layer any linear extension of inclusion. Call this
order L. It extends strict inclusion, and \(E_n\) is a final segment.
Each \(E_n\) is well ordered in L. Otherwise a strictly decreasing
sequence would have a subsequence all assigned the same track; on this
track it would be a strictly decreasing inclusion sequence \(I_0\) ⊋
\(I_1\) ⊋ \ldots{} . Choose \(x_j\) in the track inside \(I_j\) and
outside \(I_{j+1}\), strictly above \(a_n\), by cofinality. Then the
\(x_j\) are strictly decreasing and lie in \([a_n,x_0]\), a
contradiction.

For \(N\in\mathbb N\), scan \(E_N\) in the order \(L\). Accept \(I\) if
\(B\prec I\) for every previously accepted ideal \(B\). Write \(K_N\)
for the resulting \(\prec\)-chain. We want to let \(N\) increase, but
pointwise stabilization alone does not preserve the greedy rule: an
ideal can be rejected in every scan by a different blocker, with no
blocker surviving in the limit. To prevent that, we will stabilize the
entire restriction to each \(E_n\).

Fix \(n\). The part \(H_N=K_N\setminus E_n\) is the history before the
cut. The empty history gives one continuation. A nonempty history has a
cofinal track \(t\): among its accepted ideals, those assigned to \(t\)
are cofinal in \(L\). This follows from finiteness of the track
partition, and if the history has a last member we take its track.

The downward closure of the \(t\)-entries, taken among all ideals
assigned to \(t\), is the same for any two such histories. Otherwise a
\(t\)-entry \(e\) in one history is strictly later than every
\(t\)-entry of the other. Same-track comparability and cofinality imply
that \(B\prec e\) for every member \(B\) of the other history. That scan
started in a final segment containing some earlier accepted point, so it
also scanned \(e\) before the cut. Its rule would have accepted \(e\),
contrary to the choice of \(e\).

Now each entry of one history is contained in a \(t\)-entry of the
other: first move up to a \(t\)-entry of the same history and then use
equality of the downward closures. Consequently the two histories impose
the same test on the next ideal. Induction along the well-ordered set
\(E_n\) gives identical continuations. We have at most \(w+1\) possible
restrictions \(K_N\cap E_n\).

Choose a subsequence of \(N\) tending to infinity on which the entire
restriction to each \(E_n\) is eventually constant. Their compatible
union is a \(\prec\)-chain \(K\). It has a member before every cut.
Indeed, for \(N>n\), the ideal \(\downarrow C_N\) lies in
\(E_N\setminus E_n\), so the scan has a nonempty history there. Take an
infinite subsequence of those histories with the same cofinal track, and
fix one \(t\)-entry \(h\) from one of them. Equality of the downward
closures ensures that each of these histories has an entry at or after
\(h\) before the cut. These entries lie in the fixed set
\(E_{m(h)}\setminus E_n\). Since the whole restriction to \(E_{m(h)}\)
stabilizes, \(K\) meets that set.

To recover the greedy rule, fix an omitted ideal \(J\) and a member
\(B\in K\) earlier than \(J\). If \(B\not\prec J\), we already have a
blocker. Otherwise consider a late scan containing both \(B\) and \(J\).
It accepts \(B\) and rejects \(J\). A blocker cannot be earlier than
\(B\): by transitivity such an ideal would be strongly below \(J\). Thus
the blocker lies in the stabilized restriction to \(E_{m(B)}\) and
belongs to \(K\). This is the step for which stabilization of the whole
final segment is needed.

For each I in K with no immediate predecessor, the union D of all
earlier members of K equals I. Indeed D is a ray ideal by directedness,
countability and the absence of a largest element. If \(D\subsetneq I\),
every earlier member is \(\prec\) D because it has a strictly later
accepted point still before I. All these members precede D in L. Thus D
would be accepted strictly between all the earlier members and I, an
impossibility.

For each I in K with immediate predecessor B, choose a cofinal
increasing \(\omega\)-ray \(R_I\) in I wholly above B, possible since
\(B\prec I\). Let S be the union of these \(R_I\). It is a chain. For
every I in K, the set \(S\cap I\) is cofinal in I: this is immediate at
successor positions, and at a limit position use the union property and
the fact that each earlier member has a next accepted member still
before I (all final segments starting at a member are well ordered).
There are successor positions below every I since there is no first
position. Thus S is nonempty and has no endpoints.

Take x in \(R_I\), with B the predecessor of I. Every y in \(F_A(S)\)
incomparable to x lies in I, since y must be below some later member of
\(R_I\). Also y is strictly above every element b of B: arbitrarily high
points of \(S\cap B\) above b are below x, and all but finitely many are
comparable with y. If there were infinitely many such y, they would
contain an increasing \(\omega\)-ray. Indeed pass to one infinite track,
note that all its y are bounded below by a fixed member of B, and a
decreasing sequence would contradict the bounded-interval hypothesis.
The generated ray ideal J then satisfies \(B\prec J\) and
\(J\subsetneq I\) since x does not belong to J. It occurs strictly
between B and I in L. Every earlier accepted point before J is B or
precedes B, so J would be accepted, contradicting consecutiveness. Hence
S is protected, proving the lemma.

\section{Scattered posets}\label{scattered-posets}

Let P be a nonempty countable scattered finite-width poset, where
scattered means it contains no copy of the rational order. We find a
nonempty protected tube. The conditions are hereditary, so Section 2
then gives a maximal tube. The distinction we need is between a ray
ideal that is already minimal and a sequence of smaller ideals with no
bottom. A minimal ideal can support one end of the protected chain; a
descending sequence calls for the ladder lemma.

If P is finite, use P. If P contains no copy of
\(\zeta=\omega^*+\omega\) (the order of the integers), reverse if
necessary so that it has an increasing \(\omega\)-ray. Its down-closure
A has no infinite descending sequence, since such a sequence could be
followed by a sufficiently late tail of the ray, giving \(\zeta\). There
is an inclusion-minimal ray ideal I of A. Indeed if there were none we
could take a strictly descending sequence of ray ideals, pass to one
cofinal track and pick strictly decreasing track elements from
successive differences. Take a generating ray S of I. For x in S, every
y in \(F_P(S)\) incomparable to x is in I. Infinitely many such y would
give an increasing ray by finite width and absence of descending
sequences in A, hence a smaller ray ideal missing x. Thus S is protected
in P.

Suppose now that \(P\) contains \(\zeta\). We first localize. Bounded
copies of \(\zeta\) cannot keep recurring inside every open subposet,
because nested copies would allow us to split the order repeatedly and
build a rational chain. More precisely, there exists a nonempty convex
open subposet Q in which no bounded interval contains \(\zeta\). First
note that the convex hull of a copy of \(\zeta\) is open. Suppose for
contradiction that every nonempty convex open subposet contains a
bounded interval containing \(\zeta\). Inside any such \(O_0\) we can
recursively choose \(a_n\),\(b_n\) in \(O_n\) and nonempty convex open
\(O_{n+1}\) contained strictly between \(a_n\) and \(b_n\): use the
convex hull of the copy of \(\zeta\), whose lack of endpoints makes both
bounds strict. 

Then \(a_n\) increases and \(b_n\) decreases, with every
\(a_i\) below every \(b_j\). Adjoining an infinite descending chain
below \(a_0\) in \(O_0\) to the \(a_n\) gives a copy of \(\zeta\), and
adjoining an infinite ascending chain above \(b_0\) to the \(b_n\) gives
another. Their convex hulls are two nonempty convex open subsets of
\(O_0\), the first entirely below the second. Split one of these again
to have three such subsets in order. Recursively use the two outer
subsets for left and right children of a binary tree, choosing a marker
point in the middle subset at every node. The markers form a countable
dense linear order without endpoints: different subtrees are ordered by
their common ancestor, and between an ancestor and any descendant one
can use a suitable child of the descendant. This constructs the
rationals in P, a contradiction.

Work inside Q. If there is an increasing \(\omega\)-ray bounded above in
Q, choose one R. If only a decreasing ray bounded below exists, reverse
the order and do the same. If neither exists, choose any increasing ray
R, possible by openness. Put A = \(\downarrow_Q R\). No bounded interval
in A contains an infinite descending sequence: in the bounded-ray case
the top of any such decreasing sequence lies below some term of R. A
strictly later tail of R can be appended. The resulting chain lies
between the original interval's lower endpoint and an upper bound for R,
giving a bounded \(\zeta\) in Q, and otherwise this is true by
assumption.

If A has no inclusion-minimal ray ideal, take a strictly descending
sequence of ray ideals, thin it to a single cofinal track, and write the
result \(I_0\) ⊋ \(I_1\) ⊋ \ldots{} . Choose an increasing
\(\omega\)-ray \(C_n\) cofinal in \(I_n\) along that track and wholly
above \(I_{n+1}\), possible by same-track comparability. Then
\(C_{n+1}\) is wholly below \(C_n\). The convex hull of their union is
contained in A, is convex in P, and satisfies the ladder lemma of
Section 3 with \(a_n=\mathrm{min}\,C_n\). The chain obtained there has
no endpoints, so it is protected in \(P\) by the convexity argument in
Section 2.

Now suppose there is an inclusion-minimal ray ideal \(I\) in \(A\). It is also a
downset in Q. Consider the ray filters in Q meeting I. At least one
exists since Q has no minimal elements, and each is generated by a
decreasing ray in I after discarding an initial segment. No such ray has
a lower bound in Q (a lower bound would lie in A and give a forbidden
bounded decreasing sequence). There are consequently only finitely many
such filters: choose a coinitial track in I for each, and two rays on
the same track must be mutually coinitial since neither has a lower
bound. Choose an inclusion-minimal such filter G. At a point z in
\(I\cap G\) join a decreasing ray coinitial in G strictly below z to an
increasing ray cofinal in I strictly above z, including z. The resulting
chain S has no endpoints and lies in \(I\cap G\). Any y in \(F_Q(S)\)
incomparable to x in S is in \(I\cap G\), by both tails. Infinitely many
such y yield either an increasing ray generating a strictly smaller ray
ideal in A, or a decreasing ray generating a strictly smaller ray filter
in Q meeting I: in either case x is missing. This contradiction shows S
is protected in Q, and hence in P.

\section{Dense tracks}\label{dense-tracks}

Hollom's reduction {[}5, Theorem 1.4 and Corollary 5.12{]} suggests
putting the local tubes in convex pieces and then joining them. Here the
finite track decomposition gives a direct way to choose the pieces. A
dense set of representatives in one track separates the remaining points
into ordered fibers. Points that cannot be assigned to any fiber will
already have infinitely many incomparable neighbors in the union. We
induct on the number of nonscattered tracks. If all tracks are scattered
then P is scattered: a finite coloring of the rationals has a
monochromatic copy of the rationals, since some color must be dense in
some nonempty open interval (otherwise shrink successively to avoid each
color).

In a nonscattered track X identify points whose closed interval in X is
scattered. This is a convex equivalence relation: a finite concatenation
of scattered orders is scattered. Each class is scattered since any copy
of the rationals would have a nonscattered bounded interval. The
quotient has more than one element and is dense, since adjacent classes
would merge. Choose one representative of each class other than possible
endpoint classes and denote the resulting chain by D, indexed by
rational numbers.

Any x in \(F_P(D)\) is incomparable to at most one element of D, since
such elements form an interval in D. It has a unique cut r in the
extended reals such that \(d_q\) \ensuremath{<} x for q \ensuremath{<} r and x
\ensuremath{<} \(d_q\) for q \ensuremath{>} r. Denote these fibers by
\(P_r\). Distinct fibers are entirely ordered by interpolating a
rational between cuts. Each \(P_r\) meets X in at most one scattered
class, since distinct classes have an intervening representative. Thus
by induction each nonempty fiber contains a nonempty maximal tube. Take
the union over the fibers. This is a tube, and a point omitted inside a
fiber has infinitely many neighbors in its own tube. If x is outside
\(F_P(D)\), it is incomparable to D on an interval with infinitely many
interior rationals. For each such rational q, choose two
incomparable-to-x representatives with indices a and b satisfying a
\ensuremath{<} q \ensuremath{<} b. Each member of \(P_q\) is strictly between
those two representatives and therefore incomparable to x; it is
nonempty since it contains \(d_q\). Picking one tube point from each of
those fibers gives infinitely many neighbors of \(x\). This accounts for
the points omitted by the cut decomposition and proves maximality.

\section{From tubes to spines}\label{from-tubes-to-spines}

Let T be a maximal tube obtained above. On increasing finite exhaustions
of T, the usual height levels partition the finite induced poset into
antichains meeting a longest chain: assign to each point the size of the
longest chain ending there, which increases strictly along every chain.
Map every point to the representative of its level on that longest
chain. Since each x has only finitely many possible images (itself and
its incomparable neighbors in T), diagonalization gives a map f on T. It
is idempotent, its image is a chain, and its fibers are antichains,
since each assertion on fixed finitely many points holds on the
exhaustions after stabilization.

For x outside T, infinitely many fibers meet \(N(x)\) since each is
finite and T is maximal. In fact infinitely many fibers are wholly
incomparable to x. Otherwise infinitely many mixed fibers contain
\(z_i\) incomparable to x and \(y_i\) \ensuremath{<} x, up to reversal. Fix
i and choose another index j such that \(z_i\) and \(z_j\) are
comparable and each of \(y_i\), \(y_j\) is comparable to the other
fiber's z; this is possible by local finiteness in T and disjointness.
Then \(y_i\) \ensuremath{<} \(z_j\) and \(y_j\) \ensuremath{<} \(z_i\), as the
opposite comparisons would put z below x. Either ordering of \(z_i\) and
\(z_j\) now contradicts incomparability within a fiber. Thus enumerate
the countably many outside points and assign each to a distinct wholly
incomparable fiber, preserving the antichain property. This proves
Theorem 1. For the empty poset use the empty partition and chain.

\section{Discussion}\label{discussion}

The proof uses finite width in two different ways: to bound the number
of cofinal tracks that can determine a continuation, and to extract an
increasing or decreasing ray from an infinite set of potential
neighbors. The continuation bound is the part that turns the descending
ladder into a single construction rather than a collection of separate
width cases. Countability is also used, for the diagonal construction
and when extending antichain fibers to points outside the tube.

\section{Contributions and
verification}\label{contributions-and-verification}

I set the direction of the project: to seek a single structural
argument for finite width, rather than separate proofs for small
widths. In revising the exposition, I focused on two choices: why the
greedy construction needs entire final segments to stabilize, and why
the scattered case and the dense-track decomposition play different
roles. I also requested independent checks and Lean verification.
Generative AI was used to develop and check the proof and to draft the
manuscript. The main theorem is formalized in Lean 4.19.0. The
formal statement gives a partition into antichains and a chain meeting
each part exactly once. The formal proof uses no admitted lemmas or
additional axioms beyond Lean's standard axioms.

\section{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  R. Aharoni and V. Korman, ``Greene--Kleitman's theorem for infinite
  posets,'' \emph{Order} \textbf{9} (1992), 245--253.
  \href{https://doi.org/10.1007/BF00383948}{doi:10.1007/BF00383948}.
\item
  R. Aharoni, ``Strongly maximal matchings and strongly minimal
  covers,'' 2022.
  \href{https://arxiv.org/abs/2206.02576}{arXiv:2206.02576}, Conjecture
  2.2.
\item
  D. Duffus and T. Goddard, ``Some progress on the Aharoni--Korman
  conjecture,'' \emph{Discrete Mathematics} \textbf{250} (2002), 79--91.
  \href{https://www.math.emory.edu/~dwight/papers/22-DG-AK-Conjecture.pdf\#page=13}{Author
  copy}.
\item
  L. Hollom, ``The Aharoni--Korman conjecture is false,'' \emph{Israel
  Journal of Mathematics}.
  \href{https://doi.org/10.1007/s11856-026-2940-5}{doi:10.1007/s11856-026-2940-5}.
\item
  L. Hollom, ``The structure of FAC posets and the Aharoni--Korman
  conjecture,'' 2026.
  \href{https://arxiv.org/abs/2607.02500v2}{arXiv:2607.02500v2}.
\item
  L. Hollom and B. Randall Shaw, ``Counterexamples to conjectures on
  strong maximality and minimality,'' \emph{Electronic Journal of
  Combinatorics} \textbf{33} (2026), \#P2.11.
  \href{https://doi.org/10.37236/14948}{doi:10.37236/14948}.
\item
  I. Zaguia, ``Some progress on the Aharoni--Korman conjecture,''
  \emph{Discrete Mathematics} (2024), article 114139.
  \href{https://doi.org/10.1016/j.disc.2024.114139}{doi:10.1016/j.disc.2024.114139}.
\end{enumerate}

\end{document}